\documentclass[reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting well-aligned pairs of permutations and translation classes of Bruhat intervals}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\WA}{\mathrm{WA}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\RR}{\mathbb R}
\newcommand{\out}{\mathrm{out}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Well-aligned pairs and translation classes]{Counting well-aligned pairs of permutations and translation classes of Bruhat intervals}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Spink and Tewari introduced well-aligned pairs of permutations, for which they compute structure constants of
Schubert polynomials, and stated two conjectures about their number. We prove both. The first says that the
exponential generating function $W$ of the numbers of well-aligned pairs satisfies $W'=W^2/(2-W)$. Our proof
inserts the letters of a permutation one after the other and follows the lengths of its increasing runs. This leads
to the inviscid Burgers equation. The second says that the Bruhat intervals $[v,w]$ in $S_n$ whose lower end $v$
avoids the pattern $132$ fall into as many classes under translation as there are circular planar electrical
networks with $n$ boundary vertices. We represent the intervals by perfect matchings of $2n$ points on a line and
show that two intervals are equivalent if and only if the crossing graphs of their matchings, with the chords
numbered by their right ends, are equal. Every class contains exactly one matching of a canonical form. This leads
to an explicit bijection between the classes and the networks, under which the length of an interval is the number
of edges of a critical network.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Well-aligned pairs}

We write a permutation $w\in S_n$ as the word $w(1)w(2)\cdots w(n)$. For $n\ge1$ let $\delta(w)\in S_{n-1}$ be the
permutation whose word arises from the word of $w$ when the letter $1$ is deleted and all other letters are lowered
by $1$. Spink and Tewari \cite[Definition 2.1]{ST} call a pair $(v,w)\in S_n\times S_n$ \emph{aligned} if the
positions $i=v^{-1}(1)$ and $j=w^{-1}(1)$ of the letter $1$ satisfy
\begin{equation}\label{eq:aligned}
  i\le j\qquad\text{and}\qquad v(i)<v(i+1)<\dots<v(j).
\end{equation}
The pair is \emph{well-aligned} if it is aligned and $(\delta(v),\delta(w))$ is well-aligned. The only pair in
$S_0\times S_0$ is well-aligned by convention. Let $\WA_n$ be the set of the well-aligned pairs in $S_n\times S_n$.

These pairs come from Schubert calculus. For every well-aligned pair $(v,w)$ Spink and Tewari found combinatorial rules
for the coefficients $c^w_{u,v}$ of the class of the Richardson variety $X_v^w$ in the basis of the Schubert classes.
This covers the Richardson varieties that are irreducible components of Springer fibers, which Karp and Precup \cite{KP}
had determined.

\begin{conjecture}[Spink and Tewari {\cite[Conjecture 6.1]{ST}}]\label{conj:W}
The exponential generating function
\[
  W(x)=\sum_{n\ge0}|\WA_n|\,\frac{x^n}{n!}=1+x+3\,\frac{x^2}{2!}+17\,\frac{x^3}{3!}+147\,\frac{x^4}{4!}
  +1729\,\frac{x^5}{5!}+25827\,\frac{x^6}{6!}+\cdots
\]
satisfies the equation $W'=W^2/(2-W)$.
\end{conjecture}

They noted that the numbers $|\WA_n|$ agree for $n\le7$ with the sequence A234289 of the OEIS \cite{OEIS}.

\subsection{Translation classes}

Let $\le$ be the Bruhat order on $S_n$ and $[v,w]=\{x\in S_n:v\le x\le w\}$. Two intervals $[v,w]$ and $[v',w']$ in
$S_n$ are called \emph{translation-equivalent} if the left multiplication $x\mapsto v'v^{-1}x$ is an isomorphism of
posets from $[v,w]$ to $[v',w']$, see \cite[Section 1.2]{ST}. Then $X_{v'}^{w'}$ is a translate of $X_v^w$
\cite[Proposition 5.2]{ST}, and $c^{w'}_{u,v'}=c^w_{u,v}$ for all $u$ \cite[Fact 1.7]{ST}.

A permutation $v$ is called \emph{dominant} if it avoids the pattern $132$, that is, if there are no $i<j<k$ with
$v(i)<v(k)<v(j)$. If $v$ is dominant, then $(v,w)$ is well-aligned if and only if $v\le w$ \cite[Lemma 2.5]{ST}. For
every well-aligned pair $(v,w)$ the interval $[v,w]$ is translation-equivalent to an interval whose lower end is
dominant \cite[Proposition 2.12]{ST}. So the intervals $[v,w]$ with $v$ dominant and $v\le w$ represent the intervals of
all well-aligned pairs. There are $(2n-1)!!=1\cdot3\cdot5\cdots(2n-1)$ of them in $S_n$ \cite[Remark 2.6]{ST}, but some
of them are translation-equivalent to each other.

\begin{conjecture}[Spink and Tewari {\cite[Conjecture 6.2]{ST}}]\label{conj:classes}
The number of classes of translation-equivalent intervals $[v,w]$ in $S_n$ with $v$ dominant and $v\le w$ is the term
$a_n$ of the sequence A111088 of the OEIS, which counts circular planar electrical networks.
\end{conjecture}

In \cite{OEIS} the sequence is defined by a recurrence. It says that $a_1=1$ and
\begin{equation}\label{eq:rec}
  a_n=2(n-1)\,a_{n-1}+\sum_{j=2}^{n-2}(j-1)\,a_j\,a_{n-j}\qquad(n\ge2).
\end{equation}
The first terms are $1,2,8,52,464,5184,68928$. Alman, Lian and Tran \cite[Theorem 4.1.6]{ALT} proved that $a_n$ is the
number of equivalence classes of circular planar electrical networks with $n$ boundary vertices, see
Section~\ref{sec:networks} for the definition. A network is called critical if no network in its class has fewer edges.

\subsection{Results}

\begin{theorem}\label{thm:W}
Conjecture~\ref{conj:W} is true.
\end{theorem}

\begin{theorem}\label{thm:classes}
Conjecture~\ref{conj:classes} is true. More precisely, there is an explicit bijection from the set of classes of
translation-equivalent intervals $[v,w]$ in $S_n$ with $v$ dominant and $v\le w$ to the set of equivalence classes of
circular planar electrical networks with $n$ boundary vertices. If it maps the class of $[v,w]$ to the class of a
critical network, then this network has $\ell(w)-\ell(v)$ edges.
\end{theorem}

Here $\ell(w)$ is the length of $w$, the number of pairs $i<j$ with $w(i)>w(j)$. The number $\ell(w)-\ell(v)$ is the
dimension of $X_v^w$, and it is the same for all intervals of a class. For $n=4$ there are $1,6,14,16,10,4,1$ classes with
$\ell(w)-\ell(v)=0,1,\dots,6$. These are the numbers for networks in the table in \cite[Section 4.3]{ALT}.

\subsection{Ideas of the proofs}

\emph{Part 1} (Section~\ref{sec:part1}) proves Theorem~\ref{thm:W}. For a given $v$ the number of $w$ with $(v,w)\in\WA_n$ is
a product of lengths of increasing factors. When we build $v$ by inserting the letters $n,n-1,\dots,1$, every new letter
either begins a new run at the end of the word or cuts a run into two. This leads to a system of differential equations, whose
generating function solves the inviscid Burgers equation.

\emph{Part 2} (Sections~\ref{sec:matchings} to~\ref{sec:count}) proves Theorem~\ref{thm:classes} and does not use Part 1. The
intervals $[v,w]$ with $v$ dominant correspond to the perfect matchings of $2n$ points on a line. We number the chords of a
matching by their right ends. The graph of the crossing pairs of chords can be read off from the set $w^{-1}[v,w]$, so it is
the same for all intervals of a class. On the other hand, the class does not change if we shift the left end of a chord over a
closed part of the matching (Proposition~\ref{prop:move}). Such moves lead to a canonical matching, which can be reconstructed
from its crossing graph (Proposition~\ref{prop:rebuild}). So every class contains exactly one canonical matching. The canonical
matchings and the matchings of electrical networks are built recursively from the same pieces, the matchings with a connected
crossing graph.

\section{Part 1: the number of well-aligned pairs}\label{sec:part1}

\subsection{A product formula}

Let $v\in S_n$. For $1\le a\le n$ let $v_{\ge a}$ be the word of the letters $a,a+1,\dots,n$ in the order in which they
occur in $v$. If we lower its letters by $a-1$, we get the word of $\delta^{a-1}(v)$. Let $r_a(v)$ be the largest number $r$
such that the letter $a$ and the $r-1$ letters that follow it in $v_{\ge a}$ form an increasing sequence.

\begin{lemma}\label{lem:product}
For every $v\in S_n$ there are exactly $r_1(v)\,r_2(v)\cdots r_n(v)$ permutations $w$ with $(v,w)\in\WA_n$.
\end{lemma}

\begin{proof}
Let $i_a$ and $j_a$ be the positions of the letter $a$ in $v_{\ge a}$ and in $w_{\ge a}$. By \eqref{eq:aligned} the pair
$(\delta^{a-1}(v),\delta^{a-1}(w))$ is aligned if and only if $i_a\le j_a\le i_a+r_a(v)-1$. So $(v,w)$ is well-aligned if
and only if this holds for $a=1,\dots,n$. If we build $w$ by inserting the letters $n,n-1,\dots,1$ in this order, then $j_a$ is
the position at which $a$ is inserted into a word with $n-a$ letters. So every sequence $(j_1,\dots,j_n)$ with
$1\le j_a\le n-a+1$ belongs to exactly one $w$. Since $i_a+r_a(v)-1$ is at most the length $n-a+1$ of $v_{\ge a}$, there are
exactly $r_a(v)$ possible values of $j_a$, for every $a$.
\end{proof}

Table~\ref{tab:three} shows the case $n=3$, where $|\WA_3|=6+2+4+2+2+1=17$. For $v=213$, for example, the words $v_{\ge a}$ are
$213$, $23$ and $3$, and the four permutations $w$ are $213$, $231$, $312$ and $321$.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccc}
\toprule
$v$ & $123$ & $132$ & $213$ & $231$ & $312$ & $321$\\
\midrule
$r_1(v)$, $r_2(v)$, $r_3(v)$ & $3,2,1$ & $2,1,1$ & $2,2,1$ & $1,2,1$ & $2,1,1$ & $1,1,1$\\
number of $w$ & $6$ & $2$ & $4$ & $2$ & $2$ & $1$\\
\bottomrule
\end{tabular}
\caption{The $17$ well-aligned pairs $(v,w)$ for $n=3$.}
\label{tab:three}
\end{table}

\subsection{Inserting the letters}

The \emph{runs} of a word with distinct letters are its maximal increasing factors of consecutive letters. We build
$v\in S_n$ by inserting the letters $n,n-1,\dots,1$ in this order, so that the word is $v_{\ge a}$ after the insertion of $a$. The
new letter $a$ is smaller than all letters that are already there. So it is the first letter of a run, and there are two kinds of
steps.
\begin{enumerate}
\item[(i)] The letter $a$ is put at the end of the word. Then it forms a new run of length $1$, and $r_a(v)=1$.
\item[(ii)] The letter $a$ is put directly in front of another letter. Let $c$ be the length of the run that contains this
other letter, and let $b$ be the number of letters of this run that are to the right of $a$, so $1\le b\le c$. Then $a$ and these
$b$ letters form a run, and $r_a(v)=b+1$. The other $c-b$ letters of the old run, if there are any, remain a run.
\end{enumerate}
All other runs stay the same. We give a step the weight $r_a(v)$, and a sequence of steps the product of the weights of its steps.
By Lemma~\ref{lem:product}, $|\WA_n|$ is the sum of the weights of all sequences of $n$ steps that begin with the empty word.

For $c\ge1$ let $f_c(x)$ be the exponential generating function in which the coefficient of $x^m/m!$ is the sum of the weights of all
sequences of $m$ steps (ii) that begin with a single run of length $c$. Let $f_0=1$. A step (ii) acts on one run only, and its weight
depends only on $b$. So a sequence of steps (ii) that begins with $k$ runs of the lengths $c_1,\dots,c_k$ consists of $k$ sequences,
one for each run, which can be interleaved in all possible ways. The exponential generating function for these sequences is the product
$f_{c_1}f_{c_2}\cdots f_{c_k}$.

\begin{lemma}\label{lem:system}
We have
\begin{gather}
  f_c'=\sum_{b=1}^c(b+1)\,f_{c-b}\,f_{b+1},\qquad f_c(0)=1\qquad(c\ge1),\label{eq:system}\\
  W'=f_1\,W,\qquad W(0)=1.\label{eq:Wf}
\end{gather}
\end{lemma}

\begin{proof}
If we leave out the first step of every sequence, an exponential generating function turns into its derivative. If we begin
with one run of length $c$, the first step (ii) has the weight $b+1$ for some $b$ with $1\le b\le c$, and it leaves runs of the
lengths $c-b$ and $b+1$. This gives \eqref{eq:system}. If we begin with the empty word, the first step is of the kind (i). It has
the weight $1$ and creates a run of length $1$. The later steps form two sequences that are interleaved. The first one consists of the steps
(ii) that act on this run or on runs that have arisen from it, and it is counted by $f_1$. The second one consists of all other
steps. By itself it is a sequence of steps (i) and (ii) that begins with the empty word, so it is counted by $W$. This gives
\eqref{eq:Wf}.
\end{proof}

\subsection{The Burgers equation}

\begin{proof}[Proof of Theorem~\ref{thm:W}]
All series in this proof are formal power series with rational coefficients. Let $F(z,x)=\sum_{c\ge0}f_c(x)\,z^c$. Since
$F_z=f_1+\sum_{b\ge1}(b+1)f_{b+1}z^b$, the equations \eqref{eq:system} for all $c\ge1$, together with $f_0=1$, say that
\[
  F_x=F\,(F_z-f_1),\qquad F(z,0)=\frac1{1-z},\qquad F(0,x)=1 .
\]
Let $G=WF$. With \eqref{eq:Wf} we get
\[
  G_x=f_1WF+WF(F_z-f_1)=WF\,F_z=\frac{G\,G_z}W .
\]
Now let $t(x)=\int_0^xdu/W(u)$. This series begins with $x$, so every power series in $x$ can be written as a power series in $t$, and
conversely. Since $t'=1/W$, we have $G_t=W\,G_x$ in the variables $z$ and $t$, that is,
\begin{equation}\label{eq:burgers}
  G_t=G\,G_z,\qquad G|_{t=0}=\frac1{1-z} .
\end{equation}
This is the inviscid Burgers equation. It determines the coefficients of the powers of $t$ in $G$ one after the other. So
it has only one solution among the power series in $t$ whose coefficients are power series in $z$. We claim that this solution is
the series $H$ that is defined by
\begin{equation}\label{eq:H}
  (1-z)H=1+tH^2 .
\end{equation}
This equation, too, determines the coefficients of the powers of $t$ one after the other, and $H=1/(1-z)$ for $t=0$. Let
$U=1-z-2tH$. If we differentiate \eqref{eq:H} with respect to $t$ and with respect to $z$, we get $U\,H_t=H^2$ and $U\,H_z=H$. Hence
$U\,(H_t-HH_z)=0$. Since $U\ne0$, this gives $H_t=HH_z$, and therefore $H=G$.

For $z=0$ we have $F=1$ and $G=W$. So \eqref{eq:H} becomes
\begin{equation}\label{eq:catalan}
  W=1+tW^2,\qquad\text{that is,}\qquad t=\frac{W-1}{W^2} .
\end{equation}
We differentiate the last equation with respect to $x$ and get $1/W=t'=(2-W)\,W'/W^3$. This is the equation $W'=W^2/(2-W)$.
\end{proof}

\begin{remark}\label{rem:closed}
By \eqref{eq:catalan}, $W$ is the generating function $\sum_k\frac1{k+1}\binom{2k}k\,t^k$ of the Catalan numbers, evaluated at
$t=t(x)$. P. D. Hanna defined the sequence A234289 in \cite{OEIS} by the equation $W=1+W^2\int dx/W$, which is \eqref{eq:catalan}. So
$|\WA_n|$ is the term of this sequence with index $n$ for all $n$, and the formulas that are recorded there hold for $|\WA_n|$. For
example, integration of $W'(2-W)/W^2=1$ gives $2/W+\log W=2-x$.
\end{remark}

\section{Part 2: intervals and matchings}\label{sec:matchings}

\subsection{Bruhat order}\label{sec:bruhat}

For $w\in S_n$ and $0\le p,q\le n$ let $N_w(p,q)$ be the number of all $c\le q$ with $w(c)>n-p$. For $c<d$ let $t_{cd}$ be the
transposition of $c$ and $d$. The word of $w\,t_{cd}$ arises from the word of $w$ when the letters at the positions $c$ and $d$ are
exchanged. We use two standard facts \cite[Section 2.1]{BB}.
\begin{enumerate}
\item[(B1)] For $x,y\in S_n$ we have $x\le y$ if and only if $N_x(p,q)\le N_y(p,q)$ for all $p$ and $q$.
\item[(B2)] If $c<d$ and $w(c)>w(d)$, then $w\,t_{cd}<w$. If $c<d$ and $w(c)<w(d)$, then $w\,t_{cd}>w$.
\end{enumerate}

\subsection{Diagrams and matchings}

We draw an $n\times n$ square of cells $(r,c)$, with the rows $r=1,\dots,n$ from top to bottom and the columns $c=1,\dots,n$ from
left to right. The \emph{points} of $w\in S_n$ are the cells $(w(c),c)$. The \emph{Rothe diagram} $\cR(w)$ is the set of all cells
$(r,c)$ with $r<w(c)$ and $c<w^{-1}(r)$. With $d=w^{-1}(r)$ this means that $c<d$ and $w(c)>w(d)$. So $\cR(w)$ has $\ell(w)$ cells,
and none of them is a point of $w$. It is well known that $v$ is dominant if and only if $\cR(v)$ is a partition shape, that
is, if $\cR(v)$ contains with a cell $(r,c)$ all cells $(r',c')$ with $r'\le r$ and $c'\le c$, see \cite[Section 1.3]{ST}.

Let $v$ be dominant and $\lambda=\cR(v)$. We walk along the boundary of $\lambda$ from the lower left corner of the square to
its upper right corner, see Figure~\ref{fig:path}. The walk goes up along the rows $n,n-1,\dots,1$, in this order, and to the
right along the columns $1,2,\dots,n$, in this order. We regard its $2n$ steps as $2n$ points on a line, from left to right, and
call the step along row $r$ the \emph{opener} of row $r$ and the step along column $c$ the \emph{closer} of column $c$. A cell
$(r,c)$ lies in $\lambda$ if and only if the walk passes column $c$ before it passes row $r$. So
\begin{equation}\label{eq:cell}
  (r,c)\in\lambda\quad\text{if and only if the closer of column $c$ is left of the opener of row $r$.}
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.72]
  \fill[black!15] (0,3) rectangle (2,4);
  \draw[black!45] (0,0) grid (4,4);
  \draw[very thick] (0,0)--(0,3)--(2,3)--(2,4)--(4,4);
  \fill (0.5,0.5) circle (2.6pt);
  \fill (1.5,2.5) circle (2.6pt);
  \fill (2.5,1.5) circle (2.6pt);
  \fill (3.5,3.5) circle (2.6pt);
  \node[left] at (0,0.5) {\small $1$};
  \node[left] at (0,1.5) {\small $2$};
  \node[left] at (0,2.5) {\small $3$};
  \node[above] at (0.5,3) {\small $4$};
  \node[above] at (1.5,3) {\small $5$};
  \node[right] at (2,3.5) {\small $6$};
  \node[above] at (2.5,4) {\small $7$};
  \node[above] at (3.5,4) {\small $8$};
\end{tikzpicture}
\hspace{1.6cm}
\begin{tikzpicture}[scale=0.8]
  \draw (1,0) arc (180:0:1.5);
  \draw (3,0) arc (180:0:1);
  \draw (2,0) arc (180:0:2.5);
  \draw (6,0) arc (180:0:1);
  \draw[black!45] (0.5,0)--(8.5,0);
  \foreach \pt/\lab in {1/r4, 2/r3, 3/r2, 4/c1, 5/c2, 6/r1, 7/c3, 8/c4} {
    \fill (\pt,0) circle (2.2pt);
    \node[below] at (\pt,-0.05) {\small $\pt$};
    \node[below] at (\pt,-0.65) {\scriptsize \lab};
  }
\end{tikzpicture}
\caption{The dominant permutation $v=2314$ with $\cR(v)=\{(1,1),(1,2)\}$, the points of $w=4231$, and the matching
$M(v,w)$. Here r4 is the opener of row $4$, c1 is the closer of column $1$, and so on.}
\label{fig:path}
\end{figure}

A \emph{matching} of $2n$ points on a line is a partition of the points into $n$ pairs, which we call \emph{chords}. The left
end of a chord is its opener, the right end is its closer. The \emph{shape} of the matching is the sequence of its openers and
closers. Two chords \emph{cross} if exactly one end of the first one lies between the ends of the second one. Then also exactly
one end of the second one lies between the ends of the first one.

Let $v$ be dominant, $\lambda=\cR(v)$ and $w\in S_n$. For every $c$ we join the closer of column $c$ to the opener of row
$w(c)$. By \eqref{eq:cell} every closer is to the right of its opener if and only if no point of $w$ lies in $\lambda$. In this
case we get a matching, which we denote by $M(v,w)$. Its shape is given by $\lambda$. This dictionary between permutations and
matchings is known. The following lemma is contained in \cite[Theorem 2.3]{JVK} and its proof, by Josuat-Verg\`es and Kim, and Hersh
and Kenyon \cite[Theorem 3.8]{HK} use the dictionary to find Bruhat intervals in a partial order on electrical networks. We need parts
of the proof later.

\begin{lemma}\label{lem:matchings}
Let $v\in S_n$ be dominant, $\lambda=\cR(v)$ and $w\in S_n$. Then $v\le w$ if and only if no point of $w$ lies in $\lambda$. The
matching $M(v,v)$ is the only matching of its shape that has no crossings. The map $(v,w)\mapsto M(v,w)$ is a bijection from the
set of all pairs $(v,w)$ in $S_n\times S_n$ with $v$ dominant and $v\le w$ to the set of all matchings of $2n$ points.
\end{lemma}

\begin{proof}
There is exactly one matching without crossings for every shape: from left to right, every closer has to be joined to the last
opener on its left that has not been joined yet. Moreover, let the chords of two columns $c<d$ in $M(v,w)$ cross. Then both openers
are to the left of both closers, and the opener of row $w(c)$ is to the left of the opener of row $w(d)$. Since the openers belong to
the rows $n,n-1,\dots,1$ from left to right, this means $w(c)>w(d)$.

The matching $M(v,v)$ is defined, since no point of $v$ lies in $\cR(v)$. Suppose that the chords of two of its columns $c<d$ cross. Then
$v(c)>v(d)$, so $(v(d),c)\in\cR(v)=\lambda$. But the opener of row
$v(d)$ is to the left of the closer of column $c$. This contradicts \eqref{eq:cell}. So $M(v,v)$ has no crossings.

Let $v\le w$ and $(r,c)\in\lambda$. All cells in the rows $1,\dots,r$ and the columns $1,\dots,c$ belong to $\lambda=\cR(v)$, so
none of them is a point of $v$. This means $N_v(n-r,c)=c$. By (B1) we get $N_w(n-r,c)=c$. Hence $w(c)>r$, and $(r,c)$ is not a
point of $w$.

Conversely, suppose that no point of $w$ lies in $\lambda$. We show $v\le w$ by induction on $\ell(w)$. If $M(v,w)$ has no crossings,
then it is $M(v,v)$, and $w=v$. Otherwise let the chords of the columns $c<d$ cross. Then $w(c)>w(d)$, and $w'=w\,t_{cd}$ satisfies
$w'<w$ by (B2). In $w'$ the two closers have exchanged their openers. Since both openers are to the left of both closers, no point of
$w'$ lies in $\lambda$, and the induction hypothesis gives $v\le w'<w$.

Thus for a given $v$ the permutations $w\ge v$ correspond to the matchings of the shape given by $\lambda$. This shape determines the
matching $M(v,v)$, which is the only one of this shape without crossings, and hence $v$. So the map $(v,w)\mapsto M(v,w)$ is injective.
There are $(2n-1)!!$ pairs $(v,w)$ by \cite[Remark 2.6]{ST}, and there are as many matchings.
\end{proof}

\subsection{The crossing graph}\label{sec:graph}

We number the chords of a matching from $1$ to $n$ by their closers, from left to right. So the chord $c$ of $M(v,w)$ is the chord
of column $c$. We write $c$ also for the closer of the chord $c$, and $o_c$ for its opener. For points $a,b$ on the line, $a\prec b$
means that $a$ is to the left of $b$. For two chords $c<d$ there are three possibilities:
\begin{align*}
  o_c\prec o_d\prec c\prec d&\qquad\text{($c$ and $d$ cross)},\\
  o_d\prec o_c\prec c\prec d&\qquad\text{($c$ is nested in $d$)},\\
  o_c\prec c\prec o_d\prec d&\qquad\text{($c$ and $d$ are disjoint)}.
\end{align*}
For $M(v,w)$ we have $o_c\prec o_d$ if and only if $w(c)>w(d)$.

The \emph{crossing graph} $X(M)$ of a matching $M$ with $n$ chords has the vertices $1,\dots,n$, and $c$ and $d$ are joined by an
edge if the chords $c$ and $d$ cross. This is a labeled graph: we call two crossing graphs equal only if they have the same vertices
and the same edges. For the matching in Figure~\ref{fig:path} the edges are $12$, $13$ and $34$, the chord $2$ is nested in $3$, and
the pairs $1,4$ and $2,4$ are disjoint.

\begin{lemma}\label{lem:crossing}
Let $v$ be dominant, $v\le w$ and $M=M(v,w)$.
\begin{enumerate}
\item[(a)] For $c<d$, the chords $c$ and $d$ cross if and only if $w\,t_{cd}\in[v,w]$.
\item[(b)] The number of edges of $X(M)$ is $\ell(w)-\ell(v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $c$ and $d$ cross, then $v\le w\,t_{cd}<w$, as we saw in the proof of Lemma~\ref{lem:matchings}. If $c$ is nested in $d$,
then $w(c)<w(d)$, and $w\,t_{cd}>w$ by (B2). If $c$ and $d$ are disjoint, then the closer of column $c$ is to the left of the
opener of row $w(d)$. So $(w(d),c)$ is a cell of $\cR(v)$ by \eqref{eq:cell}. It is a point of $w\,t_{cd}$, and hence
$v\not\le w\,t_{cd}$ by Lemma~\ref{lem:matchings}.

(b) The number $\ell(w)$ counts the pairs $c<d$ with $o_c\prec o_d$, that is, the crossing pairs and the disjoint pairs. By
\eqref{eq:cell} we can assign to every disjoint pair $c<d$ the cell $(w(d),c)$ of $\cR(v)$. Different pairs have different cells.
Conversely, let $(r,c)\in\cR(v)$ and $d=w^{-1}(r)$. Then $c\prec o_d\prec d$, so $c<d$, and $c$ and $d$ are disjoint.
Therefore the number of disjoint pairs is $|\cR(v)|=\ell(v)$.
\end{proof}

\begin{proposition}\label{prop:invariant}
Let $v$ and $v'$ be dominant. If the intervals $[v,w]$ and $[v',w']$ are translation-equivalent, then
$X(M(v,w))=X(M(v',w'))$.
\end{proposition}

\begin{proof}
Let $z=v'v^{-1}$. The isomorphism $x\mapsto zx$ maps the greatest element of $[v,w]$ to the greatest element of $[v',w']$, so
$zw=w'$. Hence $w'^{-1}[v',w']=w^{-1}z^{-1}\,z[v,w]=w^{-1}[v,w]$. By Lemma~\ref{lem:crossing}(a) the pair $c,d$ is an edge of
$X(M(v,w))$ if and only if $t_{cd}\in w^{-1}[v,w]$, and the same is true for $v'$ and $w'$.
\end{proof}

We call two matchings of $2n$ points \emph{equivalent} if the intervals that belong to them by Lemma~\ref{lem:matchings} are
translation-equivalent. So equivalent matchings have the same crossing graph. The converse is Corollary~\ref{cor:complete}.

\section{A move and canonical matchings}\label{sec:canonical}

\subsection{The move}

A \emph{segment} of a matching is a nonempty set of consecutive points. A segment is \emph{stable} if every chord with one end in
the segment has both ends in it. Then the segment contains as many openers as closers.

\begin{proposition}\label{prop:move}
Let $I$ be a stable segment of a matching $M$, and suppose that the point $o$ directly after $I$ is an opener. Let $M'$ be the
matching that we get from $M$ if we move $o$ to the place directly in front of $I$ and keep all chords. Then $M$ and $M'$ are
equivalent.
\end{proposition}

So if $M$ has the points $P\,I\,o\,Q$, where $P$ and $Q$ stand for the points before $I$ and after $o$, then $M'$ has the points
$P\,o\,I\,Q$. For example, if $M$ has the chords $13$, $24$ and $56$, where $13$ is the chord with the ends $1$ and $3$, and if $I$
consists of the first four points, then $M'$ has the chords $24$, $35$ and $16$. Here $M$ belongs to the interval $[231,321]$ and $M'$
to $[123,213]$, and the left multiplication by $312$ maps $231$ to $123$ and $321$ to $213$.

For the proof we describe the Bruhat order in terms of matchings. For a matching $x$ and $p,q\ge0$ let $N_x(p,q)$ be the number of
chords of $x$ whose opener is one of the first $p$ openers and whose closer is one of the first $q$ closers. For $x=M(v,w)$ this is
the number $N_w(p,q)$ from Section~\ref{sec:bruhat}, because the first $p$ openers are those of the rows $n,n-1,\dots,n-p+1$. For
matchings $x$ and $y$ of the same shape we write $x\le y$ if $N_x(p,q)\le N_y(p,q)$ for all $p$ and $q$. By (B1),
$M(v,w_1)\le M(v,w_2)$ is the same as $w_1\le w_2$ in the Bruhat order. So if $M=M(v,w)$, and if $M_0=M(v,v)$ is the matching without
crossings that has the shape of $M$, then the elements of $[v,w]$ correspond to the matchings $x$ of the shape of $M$ with
$M_0\le x\le M$.

\begin{proof}[Proof of Proposition~\ref{prop:move}]
First let $M$ be any matching with a stable segment $I$. Let $n$ be the number of chords of $M$, let $m$ be the number of chords in $I$,
and let $j$ openers and $h$ closers lie to the left of $I$. Let $\cS(M,I)$ be the set of all matchings $x$ that have the same shape as $M$
and for which $I$ is stable. Such an $x$ consists of a matching $x_I$ of the points in $I$ and a matching $x_\out$ of the points outside
$I$.

\medskip
\emph{Claim 1. For $x,y\in\cS(M,I)$ we have $x\le y$ if and only if $x_I\le y_I$ and $x_\out\le y_\out$.}

For given $p$ and $q$ let $p_I$ be the number of openers in $I$ among the first $p$ openers of $M$, and let $q_I$ be the number of
closers in $I$ among the first $q$ closers of $M$. Every chord of $x$ lies either in $I$ or outside $I$. So
\begin{equation}\label{eq:split}
  N_x(p,q)=N_{x_I}(p_I,q_I)+N_{x_\out}(p-p_I,q-q_I),
\end{equation}
and the same holds for $y$, with the same numbers $p_I$ and $q_I$. This shows that $x_I\le y_I$ and $x_\out\le y_\out$ imply $x\le y$.

Now let $x\le y$. First let $0\le p',q'\le n-m$. The openers in $I$ are the openers with the numbers $j+1,\dots,j+m$. We choose $p=p'$ if
$p'\le j$, and $p=p'+m$ if $p'>j$. Then $p_I=0$ in the first case, $p_I=m$ in the second case, and $p-p_I=p'$ in both cases. In the same
way we choose $q=q'$ if $q'\le h$, and $q=q'+m$ if $q'>h$. Then $q_I\in\{0,m\}$ and $q-q_I=q'$. The number $N_{x_I}(p_I,q_I)$ is $m$ if
$p_I=q_I=m$, and otherwise it is $0$. So it is the same for $x$ and for $y$. Therefore $N_x(p,q)\le N_y(p,q)$ and \eqref{eq:split} give
$N_{x_\out}(p',q')\le N_{y_\out}(p',q')$. This proves $x_\out\le y_\out$.

Next let $0\le p',q'\le m$, and choose $p=j+p'$ and $q=h+q'$. Then $p_I=p'$ and $q_I=q'$, and the second term in \eqref{eq:split} is
$N_{x_\out}(j,h)$. The first $h$ closers lie to the left of $I$, and the openers to which they are joined lie still further to the left.
So these are among the first $j$ openers, and $N_{x_\out}(j,h)=h$. The same holds for $y$. Therefore $N_x(p,q)\le N_y(p,q)$ gives
$N_{x_I}(p',q')\le N_{y_I}(p',q')$. This proves $x_I\le y_I$.

\medskip
\emph{Claim 2. If $x$ has the same shape as $M$ and $x\le M$, then $x\in\cS(M,I)$.}

In $M$ the first $h$ closers are joined to openers to the left of $I$, and the $m$ closers in $I$ are joined to openers in $I$. So
$N_x(j,h+m)\le N_M(j,h+m)=h$. In $x$, too, each of the first $h$ closers is joined to an opener to its left, and so to one of the first
$j$ openers. These $h$ chords are already counted in $N_x(j,h+m)$. So none of the $m$ closers in $I$ is joined in $x$ to an opener to the
left of $I$. Hence each of them is joined to an opener in $I$. Since $I$ contains only $m$ openers, $I$ is stable for $x$.

\medskip
\emph{The isomorphism.} Now let $M$, $M'$ and $o$ be as in the proposition. The segment $I$ is stable for $M'$ as well, and the points
outside $I$ have the same order $P\,o\,Q$ in $M$ and in $M'$. So the matchings $M_\out$ and $M'_\out$ are equal, and in particular they have
the same shape. For $x\in\cS(M,I)$ let $\varphi(x)$ be the matching with the shape of $M'$ that consists of the same matchings $x_I$ and
$x_\out$. Then $\varphi$ is a bijection from $\cS(M,I)$ to $\cS(M',I)$. By Claim 1 for $M$ and for $M'$, we have $x\le y$ if and only if
$\varphi(x)\le\varphi(y)$.

Clearly $\varphi(M)=M'$. Let $M_0$ and $M_0'$ be the matchings without crossings that have the shapes of $M$ and of $M'$. Then
$M_0\le M$ by Lemma~\ref{lem:matchings}, and so $M_0\in\cS(M,I)$ by Claim 2. The matching $\varphi(M_0)$ has the shape of $M'$. Its
chords in $I$ do not cross each other, its chords outside $I$ do not cross each other, and a chord in the stable segment $I$ never crosses a
chord outside $I$. So $\varphi(M_0)=M_0'$. By Claim 2 for $M$ and for $M'$, all matchings $x$ of the shape of $M$ with $M_0\le x\le M$ lie in
$\cS(M,I)$, and all matchings $x'$ of the shape of $M'$ with $M'_0\le x'\le M'$ lie in $\cS(M',I)$. Therefore $\varphi$ restricts to an
isomorphism of posets
\begin{equation}\label{eq:iso}
  \{x:M_0\le x\le M\}\longrightarrow\{x':M_0'\le x'\le M'\} .
\end{equation}

\medskip
\emph{It is a left multiplication.} Let $M=M(v,w)$ and $M'=M(v',w')$. The move does not change the order of the closers. It changes only
the numbers of the openers: there is a permutation $z\in S_n$, which depends only on the shape of $M$ and on $I$, such that the opener that
belongs to row $r$ in $M$ belongs to row $z(r)$ in $M'$. If $x=M(v,u)$ is an element of $\cS(M,I)$, then $x$ joins the closer of column $c$ to
the opener of row $u(c)$, and $\varphi(x)$ joins the same closer to the same opener, which is now the opener of row $z(u(c))$. So
$\varphi(M(v,u))=M(v',zu)$. For $x=M_0$ this says $zv=v'$. Hence \eqref{eq:iso} is the map $u\mapsto zu$ from $[v,w]$ to $[v',w']$ with
$z=v'v^{-1}$, and it is an isomorphism of posets.
\end{proof}

\subsection{Canonical matchings and full matchings}\label{sec:full}

We call a matching \emph{canonical} if it has no stable segment that is directly followed by an opener. We number the points of a matching
from left to right, and call it \emph{full} if it has no stable segment that begins at a point with an even number. Full matchings belong to
electrical networks, see Section~\ref{sec:networks}. The empty matching is canonical and full.

\begin{lemma}\label{lem:reduce}
Every matching is equivalent to a canonical matching.
\end{lemma}

\begin{proof}
As long as the matching is not canonical, we apply Proposition~\ref{prop:move}. If $I$ contains $m$ chords, the move shifts $o$ to the left by
$2m$ places and each of the $m$ openers in $I$ to the right by one place. So the sum of the positions of all openers decreases by $m\ge1$. Hence
after finitely many moves no further move is possible.
\end{proof}

Next we describe how a matching is composed of smaller ones. A matching with at least one chord is called \emph{connected} if its crossing
graph is connected. Let $M$ be a matching with $n\ge1$ chords. Its last point is the closer of the chord $n$. Let $T$ be the set of the
chords in the connected component of $X(M)$ that contains the vertex $n$, and let $k=|T|$. The $2k$ ends of the chords in $T$ divide the
other points of $M$ into $2k$ sets of consecutive points, one directly in front of each of these ends. We call them the \emph{gaps} of $M$. A
gap can be empty.

\begin{lemma}\label{lem:gaps}
Every nonempty gap is a stable segment.
\end{lemma}

\begin{proof}
We first note the following. Let $e,f,g$ be chords such that $f$ and $g$ cross, but neither of them crosses $e$. If $f$ lies between the ends
of $e$, then so does $g$. For $g$ has an end between the ends of $f$, and so between the ends of $e$. Since $g$ does not cross $e$, its other
end lies there, too.

Suppose that a gap is not stable. Then there is a chord $e\notin T$ whose ends lie in two different gaps. Between them there is an end of a
chord $f\in T$. Since $f$ does not cross $e$, both ends of $f$ lie between the ends of $e$. Since $T$ is connected and no chord in $T$ crosses
$e$, our remark shows that all chords in $T$ lie between the ends of $e$. But the last point of $M$ is an end of a chord in $T$. This is a
contradiction.
\end{proof}

So we can regard $T$ as a connected matching of $2k$ points and every gap as a matching, which can be empty. Conversely, let a connected
matching $T$ with $k$ chords and a sequence of $2k$ matchings with $n-k$ chords together be given. If we place these $2k$ matchings in front of
the $2k$ points of $T$, we get a matching with $n$ chords. Chords in different gaps do not cross, and chords in the gaps do not cross the
chords of $T$. So $T$ is the component that contains the last chord, and the given matchings are the gaps.

\begin{lemma}\label{lem:structure}
Let $M$ be a matching with at least one chord.
\begin{enumerate}
\item[(a)] $M$ is canonical if and only if the gaps in front of the openers of $T$ are empty and the gaps in front of the closers of $T$ are
canonical matchings.
\item[(b)] $M$ is full if and only if the gaps in front of the $2$nd, $4$th, \dots, $2k$th point of $T$ are empty and the gaps in front of the
$1$st, $3$rd, \dots, $(2k-1)$st point of $T$ are full matchings.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $I$ be a stable segment of $M$. We show that $I$ contains the last point of $M$ or lies in a gap. Suppose that $I$ contains an end of a chord
$f\in T$. Then it contains both ends of $f$ and all points between them. A chord that crosses $f$ has an end there. So $I$ contains all chords
that cross $f$, and since $T$ is connected, it contains all chords in $T$ and the last point of $M$.

(a) Let $M$ be canonical. By Lemma~\ref{lem:gaps} a nonempty gap is a stable segment, so the point after it is not an opener. A stable segment of a
gap is also a stable segment of $M$, so the gaps are canonical. Conversely, let $M$ have the structure described in (a), and let $I$ be a stable
segment of $M$. If $I$ contains the last point of $M$, then no point follows. Otherwise $I$ lies in a gap. If $I$ ends where the gap ends, then the
next point is a closer of $T$. If not, the next point lies in the gap, and it is not an opener, because the gap is canonical.

(b) Every stable segment has an even number of points, and so has every gap. Hence the number of the $i$th point of $T$ as a point of $M$ has the same
parity as $i$, and a nonempty gap in front of it begins at a point of $M$ whose number has the parity of $i$, too. In particular, if $i$ is odd, then a
point of the gap has the same parity in $M$ as in the gap, considered as a matching by itself. Let $M$ be full. By Lemma~\ref{lem:gaps} a nonempty gap
is a stable segment, so it is in front of the $i$th point of $T$ for an odd $i$. Since its stable segments are stable segments of $M$, it is full.
Conversely, let $M$ have the structure described in (b), and let $I$ be a stable segment of $M$. If $I$ contains the last point of $M$, which has the
even number $2n$, then $I$ begins at an odd point. Otherwise $I$ lies in a gap in front of the $i$th point of $T$ for an odd $i$, and it begins at an odd
point, because the gap is full.
\end{proof}

\section{The crossing graph determines the canonical matching}\label{sec:rebuild}

\begin{lemma}\label{lem:connected}
A connected matching is determined by its crossing graph.
\end{lemma}

\begin{proof}
Let $T$ be a connected matching and $X=X(T)$. The closers are ordered by their numbers. For two chords $c<d$ we have $c\prec o_d$ if and only if $c$ and $d$ are disjoint, and $o_d\prec o_c$ if and
only if $c$ is nested in $d$. For $c\ge d$ we have $o_d\prec c$ in any case. So the order of all points is known if we know for every two chords $c<d$ that
do not cross whether $c$ is nested in $d$ or $c$ and $d$ are disjoint. We show that $X$ determines this.

Let $c<d$ be two chords that do not cross. A chord $g$ that does not cross $d$ has either both ends or no end between $o_d$ and $d$. We say that $g$
is \emph{inside} $d$ in the first case and \emph{outside} $d$ in the second case. If $g<d$ and $g$ is outside $d$, then
\begin{equation}\label{eq:left}
  g\prec o_d ,
\end{equation}
because $g\prec d$. In particular, $c$ is nested in $d$ if it is inside $d$, and $c$ and $d$ are disjoint if $c$ is outside $d$.

Let $E$ be the set of the chords that cross $d$, and let $K$ be the connected component that contains $c$ in the graph that is left when $d$ and the
vertices in $E$ are removed from $X$. No chord in $K$ crosses $d$. By the remark at the beginning of the proof of Lemma~\ref{lem:gaps}, two crossing
chords that do not cross $d$ are either both inside or both outside $d$. So all chords in $K$ are on the same side of $d$ as $c$.

If $K$ contains a chord $g>d$, then $d\prec g$, so $g$ is outside $d$, and $c$ and $d$ are disjoint.

Now let all chords in $K$ be smaller than $d$. Since $X$ is connected, some chord $g\in K$ crosses a chord $e\notin K$. We have $e\ne d$, since $g$
does not cross $d$. By the definition of $K$ this means $e\in E$. Choose any such pair $g,e$.
\begin{itemize}
\item Let $e>d$. Since $e$ and $d$ cross, we have $o_d\prec o_e$. If $g$ were outside $d$, then $g\prec o_d\prec o_e$ by \eqref{eq:left}, and $g$ would
not cross $e$. So $g$ is inside $d$, and $c$ is nested in $d$.
\item Let $e<d$. Since $e$ and $d$ cross, we have $o_e\prec o_d\prec e$. If $g$ is outside $d$, then $g\prec o_d\prec e$ by \eqref{eq:left}, and so
$g<e$. If $g$ is inside $d$, then $o_e\prec o_d\prec o_g$, and since $e$ and $g$ cross, we get $e\prec g$, and so $g>e$. Hence $c$ is nested in $d$ if
$g>e$, and $c$ and $d$ are disjoint if $g<e$.
\end{itemize}
The set $K$ and the numbers $d$, $e$, $g$ can be read off from the labeled graph $X$. So $X$ decides in every case whether $c$ is nested in $d$.
\end{proof}

\begin{proposition}\label{prop:rebuild}
A canonical matching is determined by its crossing graph.
\end{proposition}

\begin{proof}
We use induction on the number $n$ of chords. For $n=0$ there is nothing to show. Let $M$ be a canonical matching with $n\ge1$ chords. The graph
$X(M)$ determines the set $T$, because $T$ is the component of the vertex $n$. The crossing graph of the connected matching $T$ is the subgraph of $X(M)$
on the vertices in $T$, with new labels in the same order. So the matching $T$ is determined by Lemma~\ref{lem:connected}. Let $t_1<\dots<t_k=n$ be the
numbers of the chords in $T$, and let $t_0=0$. By Lemma~\ref{lem:structure}(a) all nonempty gaps are in front of closers of $T$. So the gap in front of the
closer $t_i$ contains the closers with the numbers strictly between $t_{i-1}$ and $t_i$, and no others. By Lemma~\ref{lem:gaps} it consists of the chords
with these numbers. It is a canonical matching, and its crossing graph is the subgraph of $X(M)$ on these vertices. By the induction hypothesis it is
determined by this subgraph. So all gaps are determined, and with them $M$.
\end{proof}

\begin{corollary}\label{cor:complete}
Two matchings of $2n$ points are equivalent if and only if their crossing graphs are equal. Every equivalence class contains exactly one canonical
matching.
\end{corollary}

\begin{proof}
Equivalent matchings have the same crossing graph by Proposition~\ref{prop:invariant}. Conversely, let $X(M)=X(M')$. By Lemma~\ref{lem:reduce} there are
canonical matchings $M_1$ and $M_1'$ that are equivalent to $M$ and to $M'$. Then $X(M_1)=X(M)=X(M')=X(M_1')$, and $M_1=M_1'$ by
Proposition~\ref{prop:rebuild}. So $M$ and $M'$ are equivalent. In the same way we see that two canonical matchings in one class are equal.
\end{proof}

The set $w^{-1}[v,w]$ determines the crossing graph by Lemma~\ref{lem:crossing}(a). So for dominant $v$ and $v'$ the intervals $[v,w]$ and $[v',w']$ are
translation-equivalent as soon as $w^{-1}[v,w]=w'^{-1}[v',w']$ as sets.

\begin{example}\label{ex:three}
For $n=3$ there are $15$ matchings and $8$ classes. Figure~\ref{fig:classes} shows the canonical matchings. The first four classes contain $5$, $2$, $1$ and
$3$ matchings, the others only one. The three matchings with exactly two crossings show the three cases at the end of the proof of
Lemma~\ref{lem:connected}. We have $d=3$, $e=1$, $g=2$ in the first one, $d=3$, $e=2$, $g=1$ in the second one, and $d=2$, $e=3$, $g=1$ in the third one.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.42]
  \foreach \sx/\sy/\iv/\gr in {0/0/{$[123,123]$}/{no edges}, 9/0/{$[123,213]$}/{$12$}, 18/0/{$[213,312]$}/{$13$},
      27/0/{$[123,132]$}/{$23$}, 0/-7.8/{$[123,312]$}/{$12$, $13$}, 9/-7.8/{$[213,321]$}/{$12$, $23$},
      18/-7.8/{$[123,231]$}/{$13$, $23$}, 27/-7.8/{$[123,321]$}/{$12$, $13$, $23$}} {
    \begin{scope}[shift={(\sx,\sy)}]
      \draw[black!45] (0.5,0)--(6.5,0);
      \foreach \pt in {1,...,6} {\fill (\pt,0) circle (4pt);}
      \node at (3.5,3.4) {\small \iv};
      \node at (1.9,-2.6) {\small \gr};
      \draw[black!45] (5.3,-2.6) circle (1);
      \fill (5.3,-1.6) circle (4.5pt);
      \fill (6.166,-3.1) circle (4.5pt);
      \fill (4.434,-3.1) circle (4.5pt);
    \end{scope}
  }
  \begin{scope}[shift={(0,0)}]
    \foreach \lx/\rad in {1/2.5, 2/1.5, 3/0.5} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {4/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
  \end{scope}
  \begin{scope}[shift={(9,0)}]
    \foreach \lx/\rad in {1/2.5, 2/1, 3/1} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {4/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
    \draw[thick] (5.3,-1.6)--(6.166,-3.1);
  \end{scope}
  \begin{scope}[shift={(18,0)}]
    \foreach \lx/\rad in {1/1, 2/2, 4/0.5} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {3/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
    \draw[thick] (5.3,-1.6)--(4.434,-3.1);
  \end{scope}
  \begin{scope}[shift={(27,0)}]
    \foreach \lx/\rad in {1/2, 2/2, 3/0.5} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {4/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
    \draw[thick] (6.166,-3.1)--(4.434,-3.1);
  \end{scope}
  \begin{scope}[shift={(0,-7.8)}]
    \foreach \lx/\rad in {1/1.5, 2/2, 3/1} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {4/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
    \draw[thick] (5.3,-1.6)--(4.434,-3.1)--(6.166,-3.1);
  \end{scope}
  \begin{scope}[shift={(9,-7.8)}]
    \foreach \lx/\rad in {1/1, 2/1.5, 4/1} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {3/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
    \draw[thick] (5.3,-1.6)--(6.166,-3.1)--(4.434,-3.1);
  \end{scope}
  \begin{scope}[shift={(18,-7.8)}]
    \foreach \lx/\rad in {1/2, 2/1, 3/1.5} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {4/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
    \draw[thick] (6.166,-3.1)--(5.3,-1.6)--(4.434,-3.1);
  \end{scope}
  \begin{scope}[shift={(27,-7.8)}]
    \foreach \lx/\rad in {1/1.5, 2/1.5, 3/1.5} {\draw (\lx,0) arc (180:0:\rad);}
    \foreach \pt/\lab in {4/1, 5/2, 6/3} {\node[below] at (\pt,-0.1) {\scriptsize $\lab$};}
    \draw[thick] (5.3,-1.6)--(6.166,-3.1)--(4.434,-3.1)--(5.3,-1.6);
  \end{scope}
\end{tikzpicture}
\caption{The eight classes for $n=3$: the interval $[v,w]$ that belongs to the canonical matching, this matching with its chords numbered by their
closers, the edges of its crossing graph, and the critical network that corresponds to the class by Theorem~\ref{thm:classes}, with $V_1$ at the top,
$V_2$ on the right and $V_3$ on the left.}
\label{fig:classes}
\end{figure}

\section{The number of classes}\label{sec:count}

\subsection{Generating functions}

Let $b_n$ be the number of classes of translation-equivalent intervals $[v,w]$ in $S_n$ with $v$ dominant and $v\le w$. By
Lemma~\ref{lem:matchings} and Corollary~\ref{cor:complete}, $b_n$ is the number of canonical matchings with $n$ chords. Let $c_k$ be the number of
connected matchings with $k$ chords, and let
\[
  D(x)=1+\sum_{n\ge1}(2n-1)!!\,x^n,\qquad C(x)=\sum_{k\ge1}c_k\,x^k,\qquad B(x)=1+\sum_{n\ge1}b_n\,x^n .
\]
The series $D(x)$ counts all matchings by their number of chords. By Section~\ref{sec:full}, a matching with at least one chord consists of a connected
matching with $k\ge1$ chords and of $2k$ arbitrary matchings. By Lemma~\ref{lem:structure}(a), a canonical one consists of a connected matching with $k\ge1$
chords and of $k$ canonical matchings, one for every closer. So
\begin{equation}\label{eq:DB}
  D(x)=1+C\bigl(x\,D(x)^2\bigr),\qquad B(x)=1+C\bigl(x\,B(x)\bigr) .
\end{equation}
The first equation is well known, see \cite{FN} and \cite[Section 7.1]{Borinsky}. The first numbers $c_k$ are $1,1,4,27,248$.

\begin{proposition}\label{prop:count}
We have $B\bigl(x\,D(x)\bigr)=D(x)$. The numbers $b_n$ satisfy $b_1=1$ and the recurrence \eqref{eq:rec}. So $b_n=a_n$ for all $n\ge1$.
\end{proposition}

\begin{proof}
Let $y=x\,D(x)$. Since this series begins with $x$, there is a power series $\widetilde B$ with $\widetilde B(y)=D(x)$. The first equation in
\eqref{eq:DB} says that $\widetilde B(y)=1+C(y\,\widetilde B(y))$. The second equation in \eqref{eq:DB} determines the coefficients of $B$ one after
the other, so $B$ is the only power series with this property. Hence $\widetilde B=B$.

We have $(2n-1)!!=(2n-1)\,(2n-3)!!$ for $n\ge1$, where $(-1)!!=1$. This says that
\begin{equation}\label{eq:Dode}
  D=1+x\,D+2x^2D' .
\end{equation}
Now we differentiate $B(y)=D(x)$ with respect to $x$. In the following we write $B$ and $B'$ for $B(y)$ and $B'(y)$. We get
$B'\cdot(D+x\,D')=D'$. With $D=B$ and $x=y/B$ this gives $D'=B^2B'/(B-y\,B')$. We insert this in \eqref{eq:Dode} and obtain
\[
  B=1+y+\frac{2y^2B'}{B-y\,B'},\qquad\text{that is,}\qquad(B-1-y)\,(B-y\,B')=2y^2B' .
\]
Since $b_1=c_1=1$, we have $B-1-y=\sum_{i\ge2}b_iy^i$ and $B-y\,B'=1-\sum_{j\ge2}(j-1)b_jy^j$. For $n\ge2$ the coefficients of $y^n$ on both sides
are
\[
  b_n-\sum_{j=2}^{n-2}(j-1)\,b_j\,b_{n-j}=2(n-1)\,b_{n-1} .
\]
This is the recurrence \eqref{eq:rec}.
\end{proof}

This proves the first statement of Theorem~\ref{thm:classes}.

\begin{remark}\label{rem:formulas}
P. D. Hanna recorded the equation $B(x\,D(x))=D(x)$ for the sequence A111088 in \cite{OEIS} in 2006, without a proof. Alman, Lian and Tran proved the
recurrence \eqref{eq:rec} for the numbers of networks, quoted Hanna's equation, and sketched a proof of an equivalent statement
\cite[Theorem 4.1.8]{ALT}: the coefficient of $y^{n-1}$ in $B(y)^n$ is $n\,(2n-3)!!$. (There the constant term of the series has to be $1$.) They also proved
that $a_n/(2n-1)!!$ tends to $e^{-1/2}$ \cite[Theorem 4.2.6]{ALT}. So for large $n$ there are about $0.61$ times as many classes as intervals.
\end{remark}

\subsection{Electrical networks}\label{sec:networks}

We recall what we need from \cite{ALT}, which is based on \cite{CGV} and \cite{CIM}. A \emph{circular planar graph} is a graph that is embedded in a disk
and has $n\ge1$ vertices $V_1,\dots,V_n$, in clockwise order, on the boundary of the disk, the boundary vertices. With a positive conductance on every
edge it is a \emph{circular planar electrical network}, and its response matrix describes the currents at the boundary vertices as functions of the
voltages there. Two circular planar graphs with $n$ boundary vertices are \emph{equivalent} if there are conductances for which they have the same response
matrix. These are the equivalence classes in Theorem~\ref{thm:classes}, because the networks are counted without their conductances. A graph is
\emph{critical} if it has the smallest number of edges in its class, see \cite[Theorem 2.3.8]{ALT}.

We choose $2n$ points on the boundary of the disk and number them from $1$ to $2n$ in clockwise order, such that $V_i$ lies between the points $2i-1$ and
$2i$ for all $i$. The medial graph of a critical graph consists of $n$ curves that join these points in pairs. Two curves cross at most once, and the
crossings correspond to the edges of the critical graph \cite[Section 2.4]{ALT}. If we cut the boundary between the points $2n$ and $1$ and draw it as a
line, we get a matching of $2n$ points, and two of its chords cross if and only if the two curves do. Alman, Lian and Tran call a line
$V_iV_j$ with $i<j$ a \emph{dividing line} if no curve joins two points on different sides of it. The points on one side of $V_iV_j$ are
$2i,2i+1,\dots,2j-1$. So $V_iV_j$ is a dividing line if and only if these points form a stable segment of the matching. Since stable segments have an even
number of points, there is no dividing line if and only if the matching is full in the sense of Section~\ref{sec:full}.

\begin{theorem}[Alman, Lian and Tran {\cite[Theorem 2.4.6]{ALT}}]\label{thm:ALT}
This gives a bijection from the set of equivalence classes of circular planar graphs with $n$ boundary vertices to the set of full matchings of $2n$
points. The number of edges of a critical graph is the number of crossings of its matching.
\end{theorem}

By Lemma~\ref{lem:structure} the full matchings are built in the same way as the canonical ones. Only the places of the gaps are different. We define a map
$\Phi$ from the canonical matchings to the full matchings by recursion. The empty matching is mapped to itself. Let $M$ be a canonical matching with at least
one chord, and let $J_1,\dots,J_k$ be the gaps of $M$ in front of the closers of $T$, from left to right. Then $\Phi(M)$ consists of the same connected
matching $T$ and of the matchings $\Phi(J_1),\dots,\Phi(J_k)$, where $\Phi(J_i)$ is placed directly in front of the $(2i-1)$st point of $T$.

\begin{proposition}\label{prop:bijection}
For every $n$ the map $\Phi$ is a bijection from the set of canonical matchings with $n$ chords to the set of full matchings with $n$ chords. The matchings
$M$ and $\Phi(M)$ have the same number of crossings.
\end{proposition}

\begin{proof}
We use induction on $n$. By Lemma~\ref{lem:structure}, a canonical matching with $n\ge1$ chords is the same as a connected matching $T$ with $k$ chords and
a sequence of $k$ canonical matchings that have $n-k$ chords together, and a full matching with $n$ chords is the same as a connected matching $T$ with $k$
chords and a sequence of $k$ full matchings that have $n-k$ chords together. By the induction hypothesis $\Phi$ is a bijection from the canonical to the full
matchings with a given number of chords less than $n$. So it is one for $n$. All crossings of $M$ are crossings in $T$ or in one of the gaps, and the same is
true for $\Phi(M)$. So the second statement follows by induction, too.
\end{proof}

For $n=3$ the four connected matchings, which are the last four in Figure~\ref{fig:classes}, are mapped to themselves. The images of the first four matchings
have the chords $12,34,56$, the chords $13,24,56$, the chords $15,26,34$ and the chords $12,35,46$. The networks in the figure belong to the images.

\begin{proof}[Proof of Theorem~\ref{thm:classes}]
The first statement was proved in Proposition~\ref{prop:count}. By Lemma~\ref{lem:matchings} and Corollary~\ref{cor:complete} every class of
translation-equivalent intervals contains exactly one interval $[v_1,w_1]$ with a canonical matching $M_1=M(v_1,w_1)$. We assign to the class the equivalence
class of circular planar graphs that belongs to the full matching $\Phi(M_1)$ by Theorem~\ref{thm:ALT}. By Proposition~\ref{prop:bijection} this is a
bijection, and a critical graph in the class has as many edges as $M_1$ has crossings. This is the number of edges of $X(M_1)$. For every interval $[v,w]$ in
the class, $X(M(v,w))=X(M_1)$ has $\ell(w)-\ell(v)$ edges by Lemma~\ref{lem:crossing}(b).
\end{proof}

Together with \cite[Theorem 4.1.6]{ALT} the bijection gives a second proof of the first statement. If every matching is counted with the weight
$q^{\text{number of crossings}}$, the equations \eqref{eq:DB} and $B(x\,D(x))=D(x)$ remain true. For electrical networks the last one is stated at the end of
\cite[Section 4.3]{ALT}.

\section{Programs}\label{sec:programs}

Two Python programs without further packages accompany this paper as ancillary files. The proofs do not use them. The program \file{verify.py} starts from the
definitions. It counts the well-aligned pairs for $n\le7$ and the translation classes for $n\le6$, and it finds as many classes with $\ell(w)-\ell(v)=r$ as there
are networks with $r$ edges in the table in \cite[Section 4.3]{ALT}. It also checks Corollary~\ref{cor:complete} and the bijection $\Phi$ for $n\le6$. The program
\file{second\_check.py} shares no code with the first one and follows the proofs. It checks the runs for $n\le14$, the moves for $n\le5$ and the formulas of
Section~\ref{sec:count} for $n\le40$. By the rule in the proof of Lemma~\ref{lem:connected} it reconstructs all canonical matchings with $6$ chords and $3000$ larger
ones from their crossing graphs.

\section{Questions}\label{sec:questions}

1. Spink and Tewari \cite[Section 6]{ST} remark that both sides of the equation $W'=W^2/(2-W)$ have a combinatorial meaning, which suggests a recursive
decomposition of well-aligned pairs. In the form $W'=\sum_{k\ge0}W^2\,(W-1)^k$ the equation says that $|\WA_{n+1}|$ is the number of ways to divide the set
$\{1,\dots,n\}$ into a sequence of $k+2$ sets, $k\ge0$, of which only the first two can be empty, and to choose an element of $\WA_m$ for every set with $m$
elements. Is there a direct bijection?

2. Is there a geometric reason for Theorem~\ref{thm:classes}? Lam \cite{Lam} constructed a compactification of the space of electrical networks with $n$ boundary
vertices. It is a disjoint union of cells $E_\tau\cong\RR_{>0}^{c(\tau)}$, one for each of the $(2n-1)!!$ matchings $\tau$ of $2n$ points, where $c(\tau)$ is the
number of crossings \cite[Proposition 4.10]{Lam}. So the intervals $[v,w]$ with $v$ dominant correspond to the cells, with
$\dim X_v^w=\ell(w)-\ell(v)=\dim E_\tau$ for $\tau=M(v,w)$, and by a theorem of Hersh and Kenyon \cite[Theorem 3.8]{HK} $[v,w]$ is isomorphic to an interval in the
closure order of the cells. The space of networks itself consists only of the cells of the full matchings. Can one see directly that these cells correspond to the
translation classes, with a partial order on the classes that corresponds to the closure order?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{ALT}
J. Alman, C. Lian, and B. Tran, Circular planar electrical networks: posets and positivity, \emph{J. Combin. Theory Ser. A} \textbf{132} (2015), 58-101. The
numbers of statements in this paper refer to the preprint of the first part, Circular planar electrical networks I: the electrical poset $EP_n$,
\href{https://arxiv.org/abs/1309.2697v1}{arXiv:1309.2697v1}.

\bibitem{BB}
A. Bj\"orner and F. Brenti, \emph{Combinatorics of Coxeter Groups}, Graduate Texts in Mathematics \textbf{231}, Springer, New York, 2005.

\bibitem{Borinsky}
M. Borinsky, Generating asymptotics for factorially divergent sequences, \emph{Electron. J. Combin.} \textbf{25} (2018), no. 4, P4.1.
\href{https://arxiv.org/abs/1603.01236}{arXiv:1603.01236}.

\bibitem{CGV}
Y. Colin de Verdi\`ere, I. Gitler, and D. Vertigan, R\'eseaux \'electriques planaires II, \emph{Comment. Math. Helv.} \textbf{71} (1996), 144-167.

\bibitem{CIM}
E. B. Curtis, D. Ingerman, and J. A. Morrow, Circular planar graphs and resistor networks, \emph{Linear Algebra Appl.} \textbf{283} (1998), 115-150.

\bibitem{FN}
P. Flajolet and M. Noy, Analytic combinatorics of chord diagrams, in: \emph{Formal Power Series and Algebraic Combinatorics (Moscow, 2000)}, Springer, Berlin,
2000, 191-201.

\bibitem{HK}
P. Hersh and R. Kenyon, Shellability of face posets of electrical networks and the CW poset property, \emph{Adv. in Appl. Math.} \textbf{127} (2021), 102178.
\href{https://arxiv.org/abs/1803.06217}{arXiv:1803.06217}.

\bibitem{JVK}
M. Josuat-Verg\`es and J. S. Kim, Generalized Dyck tilings, \emph{European J. Combin.} \textbf{51} (2016), 458-474.
\href{https://arxiv.org/abs/1410.1270}{arXiv:1410.1270}.

\bibitem{KP}
S. N. Karp and M. E. Precup, Richardson tableaux and components of Springer fibers equal to Richardson varieties, preprint, 2025.
\href{https://arxiv.org/abs/2506.20792}{arXiv:2506.20792}.

\bibitem{Lam}
T. Lam, Electroid varieties and a compactification of the space of electrical networks, \emph{Adv. Math.} \textbf{338} (2018), 549-600.
\href{https://arxiv.org/abs/1402.6261}{arXiv:1402.6261}.

\bibitem{OEIS}
OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, entries \href{https://oeis.org/A111088}{A111088} and
\href{https://oeis.org/A234289}{A234289}, read on 24 December 2026.

\bibitem{ST}
H. Spink and V. Tewari, Richardson tableaux and Schubert positivity, preprint, version 2, 29 July 2026.
\href{https://arxiv.org/abs/2510.12391v2}{arXiv:2510.12391v2}.

\end{thebibliography}
\end{document}